%% file: main.tex
\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\hypersetup{pdftitle={Supersingular curves of genus five with a free involution},pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\A}{\mathcal A}
\newcommand{\M}{\mathcal M}

\newcommand{\HH}{\mathcal H}
\newcommand{\OO}{\mathcal O}
\newcommand{\EE}{\mathcal E}
\newcommand{\FF}{\mathbf F}
\newcommand{\PP}{\mathbf P}

\newcommand{\ct}{\mathrm{ct}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Jac}{Jac}
\DeclareMathOperator{\Lie}{Lie}

\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\im}{im}

\allowdisplaybreaks[2]

\title{Supersingular curves of genus five\\with a free involution}
\author{Christopher D. Long}
\date{1 January 2027}
\begin{document}
\maketitle
\begin{abstract}
We give a proposed proof of a conjecture of Booher and Pries.
Over the algebraic closure of each finite field of odd characteristic
there is a smooth supersingular curve of genus five with a fixed-point-free
involution. For \(p\ge13\) we start at a product of a supersingular
elliptic curve and a superspecial Jacobian of genus two whose marked
elliptic Prym is ordinary. On a Li--Oort surface through this product
we follow a curve where the Prym Hasse invariant vanishes. The image
line of Verschiebung moves to first order in a local smoothing parameter.
Its derivative bounds the excess multiplicities of the remaining
\(p\)-rank condition. A degree comparison then forces a solution
over the locus of smooth curves.
\end{abstract}

\section{The covering problem}

Put \(k=\overline{\FF}_p\). All curves are projective and connected.
Supersingularity means that every Newton slope of the Jacobian is
\(1/2\). We call an abelian variety superspecial if it is isomorphic,
without its polarization, to a product of supersingular elliptic curves.

\begin{theorem}\label{thm:main}
For every odd prime \(p\) there is a connected \'etale double cover
\(Y\to X\) of smooth curves over \(k\), of genera five and three
respectively, with \(Y\) supersingular.
\end{theorem}

This is \cite[Conjecture 1.1]{BP}. The quotient \(X\) is automatically
supersingular. Booher and Pries proved the assertion for
\(p\equiv3\bmod4\) and for \(p<100\)
\cite[Theorems 1.2 and 1.3]{BP}. Ray \cite[Theorem 1.1]{Ray} obtained existence
in genera five and six without prescribing a covering. Kudo
\cite[Theorem 1.1]{Kudo} constructed genus-five double covers of a
prescribed supersingular elliptic curve. The involution sought here
has no fixed points, a distinction also made in \cite[p.~3]{Kudo}.

For an \'etale double cover defined by
\(0\ne\ell\in\Jac(X)[2]\), write \(P(X,\ell)\) for its principally
polarized Prym. The isogeny
\begin{equation}\label{eq:isogeny}
 \Jac(X)\times P(X,\ell)\longrightarrow\Jac(Y)
\end{equation}
has degree a power of two. Indeed the norm and \(1-\iota\), with
\(\iota\) the covering involution, give the reverse map and the
composites are multiplication by two. The Jacobian polarization
restricts to twice the principal Prym polarization
\cite[\S3, Corollary 2]{MumPrym}. A surface of \(p\)-rank zero
is supersingular by the denominator multiplicities and symmetry of
Newton slopes. It therefore suffices to arrange that \(\Jac(X)\) is
supersingular and \(P(X,\ell)\) has \(p\)-rank zero.

Theorem~\ref{thm:main} also gives the case
\((g,f,f')=(3,0,0)\) of the question of Celik and coauthors
\cite[Question 1.1]{Celik} about prescribed \(p\)-ranks of the
base and the Prym. In dimension three, \(p\)-rank zero still
allows the pair of slopes \(1/3,2/3\) with multiplicities three.
We require the base Jacobian to be supersingular. For results
with ordinary or almost ordinary Prym see
\cite[Theorems 1.1 and 1.2]{OP}.

Booher and Pries \cite[\S5]{BP} explain why an intersection number
alone presents a problem. Over the locus of compact-type curves one
can have whole families of solutions with singular source. We work
on a surface of polarized abelian varieties, lift a single curve to
the moduli of compact-type curves and bound the contributions of the
singular fibres there. For comparison, Long
\cite[Theorems 2 and 3]{Long} studies the generic Newton polygon
when one prescribes the \(p\)-rank of a single factor. Here we must
impose conditions on both factors simultaneously. The key estimate, Lemma~\ref{lem:count},
concerns a moving line in a Frobenius pullback. We include the
nodal fibres in this estimate.

\input{line}
\input{point}
\input{flags}
\input{node}
\input{curve}
\input{boundary}

\input{references}
\end{document}

%% file: line.tex
\section{The second \texorpdfstring{\(p\)}{p}-rank condition on a curve}\label{sec:line}

Let \(B\) be a smooth complete curve over \(k\). Suppose that
\(X\to B\) is a family of stable curves of genus three of compact
type, with a section \(\ell\) of the relative Jacobian of order
exactly two. Locally for the \'etale topology choose a representative
\(\mathcal L\) with \(\mathcal L^2\simeq\OO_X\), and let \(Y\to X\)
be the associated double cover. The fibres of \(Y\) are stable nodal
curves, possibly of noncompact type. Write \(f:Y\to B\) for the
structure map and use a superscript minus for the anti-invariants of
the involution. Put
\[
 \EE=(f_*\omega_{Y/B})^-,\qquad
 V:\EE\longrightarrow \EE^{(p)}
\]
where \((p)\) is absolute Frobenius pullback and \(V\) is dual to
Frobenius on \((R^1f_*\OO_Y)^-\). On smooth fibres these are the
Hodge bundle and Verschiebung of the Prym. In particular \(\EE\)
has rank two.

Here and below the sign ambiguity in choosing \(Y\) causes no
numerical factor. More explicitly, one may work on the
\(\boldsymbol\mu_2\)-gerbe of choices of
\((\mathcal L,\mathcal L^2\simeq\OO_X)\) representing the given
relative class. Two choices are locally isomorphic and the sign
acts by \(-1\) on \(\EE\) and on its Frobenius pullback. Determinants,
homomorphisms between lines of the same sign, and their sections
descend to \(B\). The degree of a line of sign \(-1\) is half the
degree of its descended square. All local computations can be made
on strict henselizations. The same convention applies to higher
dimensional bases.

\begin{lemma}\label{lem:det}
For any such family, including over a base of higher dimension,
\(\det\EE\) equals the Hodge line of \(X\) in the rational Picard
group.
\end{lemma}
\begin{proof}
Write \(D(M)=\det R\pi_*M\) for \(\pi:X\to B\).
The Deligne pairing in relative dimension one is
\[
 \langle M,N\rangle=D(MN)D(\OO_X)D(M)^{-1}D(N)^{-1}
\]
in multiplicative notation. It is biadditive and compatible with
base change \cite[(A.9), Theorem A.22]{BE}. Apply this to
\(M=N=\mathcal L\). The left side is torsion, and the right side
is \(D(\OO_X)^2D(\mathcal L)^{-2}\). The line \(\mathcal L\) has
multidegree zero and no nonzero section on any fibre. Indeed, a
nonzero section would be nowhere zero by connectedness and propagation
over the nodes. Duality identifies \(D(\mathcal L)\) with
\(\det\EE\) and \(D(\OO_X)\) with the Hodge line of \(X\).
These identifications are compatible with descent. More explicitly,
apply the functorial isomorphisms of the pairing to
\(\langle\mathcal L^2,\mathcal L\rangle\). Its trivialization by
\(\mathcal L^2\simeq\OO_X\) identifies the square of
\(\langle\mathcal L,\mathcal L\rangle\) with the trivial rational
line. One can do this on a presentation of the gerbe, clearing
denominators on the presentation and its overlap. Both determinant
lines have trivial sign and descend. This proves the claim.
\end{proof}

\begin{lemma}\label{lem:symp}
There is a symplectic rank-four bundle \(\HH\) with two Lagrangian
subbundles \(\EE\) and \(F((\EE^{(p)})^\vee)\), where
\(F:(\EE^{(p)})^\vee\hookrightarrow\HH\) is injective on every
fibre. The pairing between the two subbundles gives \(V\), up to sign.
\end{lemma}
\begin{proof}
Use the anti-invariant part of the first hypercohomology of the
relative complex
\[
 \OO_Y\xrightarrow{\,d\,}\omega_{Y/B}.
\]
After finite pushforward by relative Frobenius this is a complex
of coherent sheaves on \(Y^{(p)}\), since the differential kills
relative \(p\)-th powers. Its terms are flat over the base.
We recall the fibrewise argument. Global functions are constants
and the map \(H^1(\OO)\to H^1(\omega)\) is zero. For example, the
differential factors through the normalization, where this follows
from the residue description of the trace on each component.
Thus hypercohomology is an extension of \(H^1(\OO)\) by
\(H^0(\omega)\). The cup product followed by the trace on
\(H^1(\omega)\) is alternating and perfect by Serre duality on the
two graded pieces. These dimensions are constant, so over the smooth base curve
cohomology and base change give vector bundles with the indicated
pairing. The two eigenspaces are orthogonal.

Relative Frobenius on functions induces the other inclusion, from
\(H^1(\OO_{Y^{(p)}})\). On a geometric fibre the kernel of \(d\)
is precisely the sheaf of \(p\)-th powers. At a node write functions
as pairs on its two branches having the same constant term. Vanishing
of the two derivatives gives \(p\)-th powers whose roots have the
same constant term. This verifies the assertion also at the node.
The first edge map for the cohomology sheaves of the complex is
therefore injective on \(H^1(\OO_{Y^{(p)}})\). Its image is
isotropic since the cup product factors through
\(H^2(\OO_{Y^{(p)}})=0\). Projection to \(H^1(\OO_Y)\) gives the
usual Frobenius. Restricting to the minus parts proves the lemma.
\end{proof}

Assume now that \(V\) has generic rank one. Write
\[
 K=\ker V,\qquad Q=\EE/K,\qquad
 I=\text{the saturation of }\im V\text{ in }\EE^{(p)}.
\]
These are line bundles. Let \(H\) be the divisor of \(Q\to I\).
Locally its order is the minimum order of the four entries of \(V\).
The second condition is the vanishing of
\begin{equation}\label{eq:second}
 s:I\longrightarrow \EE^{(p)}/K^{(p)}=Q^{(p)} .
\end{equation}
At a smooth fibre off \(H\), this says exactly that the Prym has
\(p\)-rank zero. Indeed the second iterate of \(V\) is zero exactly
when the image is the kernel of the next map. Otherwise all iterates
have rank one. We use the usual description of \(p\)-rank as the
stable rank of Hasse--Witt. In the curve and Prym cases this
also follows from the Artin--Schreier sequence and the splitting
by the two idempotents of the involution. Compare
\cite[equations (2)--(4)]{Long}.

\begin{lemma}\label{lem:count}
Put \(L=\deg\EE\) and \(h=\deg H\). Suppose \(s\) is generically
nonzero and the second fundamental form
\[
 \partial I:I\longrightarrow(\EE^{(p)}/I)\otimes\Omega^1_B
\]
for the canonical connection on Frobenius pullback is nonzero.
If \(Z=\operatorname{div}(s)\) and \(b=\#\operatorname{Supp} Z\), then
\begin{equation}\label{eq:key}
 \frac{p+1}{2}\big((p-1)L-h\big)=\deg Z
 \ \le\ b+2g(B)-2-L-h.
\end{equation}
\end{lemma}
\begin{proof}
The annihilator of \(I\) in \((\EE^{(p)})^\vee\) maps under
\(F\) into \(\EE\) by Lemma~\ref{lem:symp}. It maps onto \(K\),
since this holds generically and the image is a subbundle even
at points of \(H\). Thus
\[
 K\simeq(\EE^{(p)}/I)^\vee,\qquad I\simeq Q(H).
\]
Consequently \(2\deg Q=(p+1)L-h\), which gives the equality
in \eqref{eq:key}. The degree of the divisor of \(\partial I\) is
\(2g(B)-2+pL-2\deg I=2g(B)-2-L-h\).
The second fundamental form is well defined with the sign
convention above since the canonical connection on a Frobenius
pullback is functorial under changes of frame and \'etale base
change. In a local frame of \(\EE\) adapted to \(K\), its Frobenius pullback
is horizontal. At a zero of \(s\) write \(I\) as the span of
\((1,z)\) in this frame. Then \(s\) is given by \(z\) and
\(\partial I\) by \(dz\) up to units. Thus a zero of multiplicity
\(m\) contributes at least \(m-1\) to the latter divisor, also when
\(p\mid m\). Summing gives the inequality.
\end{proof}

%% file: point.tex
\section{A product with an ordinary elliptic Prym}

We use \(\A_g\) for the stack of principally polarized abelian
varieties and \(\M_g^{\ct}\) for the stack of stable curves of compact
type. A product always has the product polarization. We recall some
facts about the Torelli map.

\begin{lemma}\label{lem:tor}
The compact-type Torelli map is proper and representable in genera
two and three. In genus two it is an isomorphism. In genus three,
over the indecomposable locus it is finite flat of degree two,
\'etale over the nonhyperelliptic locus.
\end{lemma}
\begin{proof}
For properness and the product polarization see
\cite[Proposition 3.4 and Theorem 4.1]{LandProper}. An automorphism
acting trivially on the Jacobian fixes every positive-genus vertex.
These include the leaves of the tree, so it fixes the whole graph.
The restrictions to the components are trivial by Torelli, by the
presence of a fixed node on every elliptic component of a reducible
curve, and by stability on rational components. This proves
representability.

In both genera the map dominates by infinitesimal Torelli at a
general smooth curve. Indeed its codifferential is multiplication
of differentials \cite[Theorem 4.3]{LandInf}, an isomorphism in
genus two and for a smooth plane quartic. Properness and
irreducibility of \(\A_g\) give surjectivity. Over indecomposables
all curves in a fibre are smooth. Strong Torelli
\cite[Theorem 12.1]{Milne} gives geometric degree one in genus two
and two over nonhyperelliptic curves in genus three, the two
identifications differing by sign. This also gives quasi-finiteness
over the indecomposables. In genus two a product comes only from the
corresponding pair of pointed elliptic curves, so the map is finite
everywhere. A finite dominant map between these smooth stacks of
the same dimension is flat by miracle flatness on \'etale charts.
The degree-one case is an isomorphism.
\end{proof}

Write \(\lambda\) for the first Chern class of the Hodge line
on any of the bases in use. The following small degree bounds will
be convenient. For a curve mapping to a smooth base, its order at a
point is the order of the pulled-back maximal ideal in its local
discrete valuation ring.

\begin{lemma}\label{lem:theta}
Let a family of principally polarized threefolds over a smooth complete
curve \(D\) have generically indecomposable fibre. Put
\(l=\deg_D\lambda\). There are at most \(18l\) product fibres.
If the generic Jacobian is nonhyperelliptic, the number of points
with product or hyperelliptic fibre is at most \(18l\). In this
case the sum of the orders of the map to \(\A_3\) at product fibres
is at most \(3l\), with orders taken on \'etale charts.
\end{lemma}
\begin{proof}
After a finite \'etale cover choose all 64 symmetric rigidified theta
line bundles \(M\) inducing the polarization. They form a torsor
under the two-torsion. For \(\pi:A\to D\), evaluation at zero is a
section of \((\pi_*M)^\vee\) of degree \(l/2\), using the degree on
the new base. Indeed \(R^i\pi_*M=0\) for \(i>0\), and
\(\pi_*M\) has rank one. In Grothendieck--Riemann--Roch the relative
tangent bundle is pulled back from the dual Hodge bundle and
\(\pi_* c_1(M)^4=0\). The last equality follows by using \([2]^*M=M^4\)
and comparing the factors \(4^4\) and \(2^6\).
This gives \(c_1(\pi_*M)=-\lambda/2\).

For a smooth Jacobian the evaluations vanishing at zero correspond to
effective theta characteristics. In genus three the 28 odd ones are
effective and an effective even one must be the hyperelliptic pencil,
which is unique if it exists \cite[\S4]{MumTheta}. In genus two precisely
six vanish, and on an elliptic curve one vanishes. On a product
evaluation is a tensor product, so at least \(64-3\cdot10=34\)
vanish, with \(64-3^3=37\) on a triple product.
Discard evaluations vanishing identically. The remaining ones have total
degree at most \(18l\). At a product at least five of these vanish,
and at least six do if the general curve is nonhyperelliptic. Each
vanishes to at least the order of the map there, since it is a local
equation on an \'etale chart of polarized threefolds with theta
characteristics. Dividing by the covering degree proves the bounds.
\end{proof}

\begin{lemma}\label{lem:ordinary}
For \(p\ge5\) there exist a smooth genus-two curve \(C\) with
superspecial Jacobian \(J_C\) and an \'etale double cover \(C'\to C\)
whose elliptic Prym \(D_0\) is ordinary. Its anti-invariant
differential is nonzero over every non-Weierstrass point of \(C\).
\end{lemma}
\begin{proof}
Order the six branch points of \(C\) and normalize the first three
to \(\infty,0,1\). The number of ordered normalized branch
configurations giving a superspecial Jacobian is
\begin{equation}\label{eq:mass}
 2\cdot6!\left(\frac{(p-1)(p^2+1)}{5760}
            -\frac12\left(\frac{p-1}{24}\right)^2\right)
 =\frac{(p-1)(p-2)(p-3)}4 .
\end{equation}
Here we used the superspecial mass formula
\cite[(2) and the table of \(v(g)\)]{GH}, subtracting the mass of
unordered pairs of supersingular elliptic curves. A product
decomposition into indecomposable principally polarized factors
is unique up to permutation, as is also seen from the components
of a theta divisor. By Lemma~\ref{lem:tor} the remaining mass is
that of the curves. The automorphism group on the branch line has
order \(\#\Aut(C)/2\) and acts freely on orderings.

Each choice of four branch points defines an elliptic double cover
of the line. If all these elliptic curves were supersingular for
every configuration counted in \eqref{eq:mass}, each of the last
three coordinates would be a zero of the Legendre Hasse polynomial
\[
 \sum_{j=0}^{(p-1)/2}\binom{(p-1)/2}{j}^{\!2} t^j .
\]
This follows by extracting the coefficient of \(x^{p-1}\) from
\((x(x-1)(x-t))^{(p-1)/2}\). There are at most
\((p-1)(p-3)(p-5)/8\) ordered triples of distinct zeros, fewer than
\eqref{eq:mass}.

Take a quadruple giving an ordinary curve. The normalization of its
fibre product with \(C\) is connected and \'etale of degree two over
\(C\), since the two quadratic extensions are distinct and their
common ramification cancels. The third quadratic subfield is branched
at the other two points and has genus zero. The pullback of the
elliptic differential spans the minus part, so the Prym is ordinary.
This pullback can vanish only over the last two branch points.
\end{proof}

%% file: flags.tex
\section{Choosing a surface and its tangent plane}

We use a Li--Oort surface with its actual family, before taking
any quotient by automorphisms. We give the details about the choice
of this surface since a surface through an arbitrary product can also
contain a curve of products.

We recall the criterion of \cite[Corollary 6.7]{Og}.
In dimension at least two, equality of the Hodge and conjugate
subspaces of first de Rham cohomology is equivalent to being a
product of supersingular elliptic curves. In particular any
two such products of the same dimension are isomorphic without
their polarizations. In contravariant Dieudonn\'e modules \(M\)
the two subspaces are \(VM/pM\) and \(FM/pM\).
Their equality is equivalent both to \(FM=VM\) and to vanishing
of the Hasse--Witt map. We use this criterion also for the
abelian surfaces below.

For a principally polarized superspecial threefold \(J\), the
Li--Oort surface \(S_J\) parametrizes polarized flags
\begin{equation}\label{eq:flag}
 (J,p\lambda_J)\longrightarrow (Y_1,\eta)
        \longrightarrow (A,\lambda_A)
\end{equation}
with successive kernels \(\alpha_p^2,\alpha_p\) and
\(\ker\eta\subset Y_1[F]\). In \eqref{eq:flag} the subscripts on
\(\lambda\) denote polarizations. Write \(\varphi:J\to A\) for the
composite, so \(\varphi^*\lambda_A=p\lambda_J\).
The surface is the projective bundle of
\(\OO(1)\oplus\OO(-1)\) over the smooth Hermitian plane curve of
degree \(p+1\). The negative section \(T\) is contracted to
\(J^{(p)}\) by the flags with composite Frobenius. The map to
\(\A_3\) is unramified away from \(T\). For the construction
of Li and Oort \cite{LO} we use the explicit accounts
in \cite[Definition 2.4, Theorems 2.5--2.6, Lemma 3.5 and
Corollary 3.4]{Pieper} and \cite[\S\S7--9]{GH}.
Writing \(R\) for a ruling fibre, we have numerically
\begin{align}
 T^2&=-2(p+1),\qquad T\cdot R=1,\qquad R^2=0,\notag\\
 \lambda&=(p-1)\big(T+2(p+1)R\big),\qquad
 K_{S_J}=-2T+(p+1)(p-4)R . \label{eq:ruled}
\end{align}
Indeed \(\lambda\cdot R=p-1\) by the Hodge calculation in
\cite[\S8]{GH}, and \(\lambda\cdot T=0\). Adjunction on \(T\)
gives the canonical class since \(T\) has genus \(p(p-1)/2\).
In particular, for an integral curve
\(D\ne T\) on \(S_J\),
\begin{equation}\label{eq:kbound}
 \lambda\cdot D>0,\qquad K_{S_J}\cdot D\le \tfrac12\lambda\cdot D .
\end{equation}

We recall the linear algebra at a superspecial value \(A\). Use a
standard symplectic frame of the contravariant Dieudonn\'e module
\(M=M(A)\) over \(W(k)\), written \(e_i,f_i\) for \(1\le i\le3\),
with \(Fe_i=f_i,\ Ff_i=-pe_i\). For products take frames on
each polarized factor separately. This is the superspecial normal form of
Li and Oort \cite{LO} as recalled in \cite[\S3.1, p.~8]{Pieper}.
One uses the principal form, removing the factor \(p\) for
the multiple polarization there. We write \(e_x,f_x\) for the corresponding
linear combinations. Modulo \(p\), the \(f_i\) span the Hodge
space and the \(e_i\) give the dual basis in its dual
\(U=\Lie A\). On the \(\FF_{p^2}\)-form of \(U\) use the Hermitian
form
\[
 (a,v)=a^{(p)t}v .
\]
Write \(a^\perp\) for the \(k\)-plane given by this equation with
right side zero and \(a\odot v=av^t+va^t\) in \(\Sym^2 U\).

\begin{lemma}\label{lem:plane}
At a point of \(S_J\setminus T\) with superspecial value \(A\),
there is an isotropic \(\FF_{p^2}\)-line \(ka\) such that
the tangent plane and the tangent to the ruling in
\(T_A\A_3=\Sym^2 U\) are
\begin{equation}\label{eq:plane}
 a\odot a^\perp,\qquad k aa^t.
\end{equation}
If \(A=E\times B_2\) with \(E\) elliptic and \(J\) is
indecomposable, the \(E\)-coordinate of \(a\) is nonzero.
\end{lemma}

\begin{proof}
Identify \(M\subset M_2=M(J)\) via \(\varphi^*\). The adjoint
isogeny \(\psi:A\to J\) gives the lattice
\(L=\psi^*M(J)=pM_2\subset M\), with \(pM\subset L\).
Thus \(L/pM\) is Lagrangian by the multiplier \(p\) of the
isogeny. Its projection to \(U\) has dimension at most one, since
\(F\) carries the projection injectively, semilinearly, into the
intersection with the Hodge space. Dimension zero would give the
Frobenius flag. Thus for a vector \(c\) we have
\begin{equation}\label{eq:lattice}
 L/pM=k(e_a+f_c)+\{f_b:a^tb=0\}.
\end{equation}
Stability under \(F\) gives \(a^ta^{(p)}=0\). Superspeciality of
\(J\) gives \(FL=VL\), or equivalently \(F^2 L=pL\). Thus
\(L/pM\) is stable under coefficientwise \(p^2\)-power, giving
the asserted rationality.

Here is the translation of the Kodaira--Spencer calculation in
\cite[Lemmas 3.1--3.3]{Pieper}. The plane in the Hodge space
spanned in that calculation by \(g_2,g_3\) is
\((pM_2/pM)\cap\omega_A\), and the line \(kg_3\) is
\(pFM_2\bmod pM\). Indeed \(g_2=p(x_1m_0-m_1)\),
\(g_3=pFm_0\) in the indicated chart, and \(pFM_2\bmod pM\)
has rank one by \eqref{eq:lattice}. The former plane is the
annihilator of \(a\), and the latter line is \(kf_{a^{(p)}}\).
Both symmetric tangent forms vanish on the square of the former
plane and kill the latter line. The fibre form kills the entire
plane. These statements follow immediately by pairing the images
of \(g_1,g_2,g_3\) in \cite[Lemma 3.3]{Pieper} with the Hodge
space, since \(c_1=pm_0\) projects to the line \(ka\).
The space of symmetric forms satisfying the first two conditions
is \(a\odot a^\perp\), of dimension two. Unramifiedness gives
equality and the fibre direction is \(kaa^t\).

Finally \(\psi^*\omega_J\) is the line \(kf_{a^{(p)}}\). If the
\(E\)-coordinate vanished, \(\psi|_E\) would have zero differential
and factor through \(E\to E^{(p)}\). Its polarization pullback
has degree \(p\) as a line bundle. The resulting map from
\(E^{(p)}\) therefore pulls back a principal polarization to a
principal polarization. It splits off a polarized elliptic factor of
\(J\), using its adjoint as retraction.
\end{proof}

\begin{lemma}\label{lem:choose}
Let \(C\) be as in Lemma~\ref{lem:ordinary}, let \(E\) be any
supersingular elliptic curve and set \(A_*=E\times J_C\).
For \(p\ge13\) there is an indecomposable \(J\) and a point
\(o\in S_J\setminus T\) over \(A_*\) for which \eqref{eq:plane}
has \(a=(1,\alpha)\), with
\[
 \alpha^{(p)t}\alpha=-1,\qquad
 k\gamma=\ker(\alpha^{(p)t}:\Lie J_C\longrightarrow k)
\]
different from the six canonical images of the Weierstrass points
of \(C\) in \(\PP(\Lie J_C)\).
\end{lemma}

\begin{proof}
Of the \(p^2+1\) rational directions over \(\FF_{p^2}\) in dimension
two, \(p+1\) are isotropic. Taking the Hermitian perpendicular
permutes the others, and the norm map onto \(\FF_p^\times\) is
surjective. Thus we can choose \(\alpha\) as asserted.

We explain how to vary the initial threefold while keeping the
ruling through \(A_*\) fixed. Start with \(M=M(A_*)\) and define
\(L\) by \eqref{eq:lattice}, taking \(a^tc\) successively to be
each element of \(\FF_{p^2}\) and \(c\) rational over this field.
These are \(p^2\) distinct lattices. Each is stable under \(F,V\)
by isotropy and rationality, and \(F^2 L=pL\). By Dieudonn\'e
theory each gives a quotient \(\psi:A_*\to J\) by a maximal
isotropic subgroup of \(A_*[p]\). The descended polarization from
\(p\lambda_{A_*}\) is principal and \(J\) is superspecial. In
detail the subgroup has contravariant module \(M/L\), and
self-orthogonality of \(L/pM\) for the alternating form gives
maximal isotropy. The adjoint has lattice inclusion
\(M\subset M_2=p^{-1}L\).

For all the choices the intermediate lattice is the same,
\begin{equation}\label{eq:mid}
 M_1=M+FM_2=M+W(k)p^{-1}f_{\widetilde{a^{(p)}}},
\end{equation}
where the tilde denotes any lift. It gives a fixed \(q:Y_1\to A_*\)
with kernel \(\alpha_p\). The quotient \(M_2/M_1\) is killed by
\(F,V\) and has length two, giving the first arrow in
\eqref{eq:flag}. For the polarization \(\eta=q^*\lambda_{A_*}\)
the dual lattice \(M_1^t\) consists of the vectors of \(M\)
pairing integrally with \(M_1\). Both \(FM_1\) and \(VM_1\) lie
in \(M_1^t\), by \(a^{(p)t}a=0\). Hence \(\ker\eta\simeq\alpha_p^2\).

The same projective line \(R\) of subgroups \(\alpha_p\subset\ker\eta\)
now occurs as a ruling for every choice. Indeed the second arrow is
the quotient by such a line, with the descended principal
polarization, and conversely these quotients give all flags with the
given first arrow. The point defined by \(q\) is off the contracted
section for every choice since the projection in \eqref{eq:lattice}
is nonzero. The distinguished points of \(R\) giving \(J^{(p)}\)
have lattices \(FM_2\subset M_1\). These \(p^2\) points are
distinct since \(F\) is injective on the isocrystal.

In this construction we used only the elementary quotient
description at a superspecial point. In particular the equality
\(M_1=M+FM_2\) holds because \(FM_2\) has one-dimensional
image modulo \(M\) by \eqref{eq:lattice}. The class of the
lift \(f_{\widetilde{a^{(p)}}}\) in \eqref{eq:mid} does not
depend on the choice of \(c\).

The fibre tangent at \(q\) has nonzero cross block
\(\alpha\) by Lemma~\ref{lem:plane}. Thus \(R\) is generically
indecomposable. Indeed a generic polarized product splitting
extends over a trait after finite base change by extending its
self-adjoint projector. The special elliptic factor at \(A_*\)
is unique and any such splitting has zero cross block, also in
the first nonconstant term after ramification. Lemma~\ref{lem:theta}
and \eqref{eq:ruled} show that at most \(18(p-1)\) points of \(R\)
are products. In fact at least five of the evaluations used in that
lemma vanish at each product, so there are at most \(18(p-1)/5\).
This is less than \(p^2\). Choose an indecomposable distinguished
value. Its inverse Frobenius twist \(J\) is indecomposable as well.
\end{proof}

Set \(S=S_J\) for this choice. The following observation will also
be used at other products on \(S\). At any superspecial value
\(E_1\times B_2\) with \(B_2\) indecomposable, write \(a=(1,\alpha)\)
using Lemma~\ref{lem:plane}. Then \(v\in a^\perp\) has the form
\(v=(u,u\alpha+w\gamma)\). The three blocks of \(a\odot v\) are
\begin{equation}\label{eq:blocks}
 2u,\qquad 2u\alpha+w\gamma,\qquad
 \alpha\odot(u\alpha+w\gamma).
\end{equation}
Here \(\gamma\) just generates the Hermitian perpendicular to
\(\alpha\). Both the cross block and the last block are injective
functions of \((u,w)\). In particular near \(o\) the product locus
is isolated, by the projector argument above applied to any
hypothetical curve of products.

%% file: node.tex
\section{The separating node and the image of Verschiebung}

We record the infinitesimal computations used at \(o\) and at the
other products. Tangent matrices always refer to the deformation
space of the polarized abelian variety with an identification of
its special fibre. In particular we do not take the quotient by
relative signs of the factors.

\begin{lemma}\label{lem:node}
Let a smooth elliptic component \(E\) meet a smooth curve \(C\) at
one separating node, with point \(P\) on \(C\). For a first-order
smoothing \(xy=t\), using \(x\) on \(E\) and \(y\) on \(C\),
the cross block of the Jacobian deformation is a nonzero scalar
times
\[
 t\,\operatorname{ev}_{E}\otimes\operatorname{ev}_{P}.
\]
Evaluation uses the indicated local parameters. The diagonal
blocks can be taken to be the deformations of the two unpointed
components. For a double cover marked only on \(C\), the elliptic
block in its Prym is the same as the \(E\)-block, and the cross
block in the Prym is nonzero for \(t\ne0\) if the anti-invariant
differential of the cover of \(C\) does not vanish above \(P\).
For a cover marked only on \(E\), the Prym has the deformation
of \(\Jac(C)\) to first order.
\end{lemma}

\begin{proof}
At a persistent node the Jacobian is the product, so the cross
block is divisible by the node parameter. We recall the first
coefficient algebraically. It suffices by linearity to take a
one-parameter smoothing with regular total space and \(xy=t\).
The Abel map to the relative Jacobian, based at a section through
the smooth locus, extends over the node. For example resolve the
rational map on the regular surface. Each exceptional rational curve
maps to a point in the special abelian variety, so the map descends
by normality. On each component it is the Abel map to its own
factor, up to translation, constant on the other factor.
This last assertion also follows by restricting the divisor of a
moving point and twisting by components to get multidegree zero.

Translate the special value at the node to zero. On opens along
\(\{0\}\times\Jac(C)\) lift a local coordinate of the \(E\)-projection
at zero to first order. The differences of lifts, divided by \(t\)
and restricted to \(\Jac(C)\), represent the normal component of the
Kodaira--Spencer class in \(H^1(\Jac(C),\OO)\otimes\Lie E\).
Indeed in local trivializations of the deformation the differences
are precisely its transition derivations applied to the coordinate.
Pull these functions back by the Abel map on the \(C\)-side.
Away from \(P\) the lifted coordinate is divisible by \(t\), so
the cocycle is the coboundary of the resulting quotients there.
At the node the coordinate has restriction \(cx+O(x^2)\) on
\(E\), with \(c\ne0\), and zero on \(C\). Substitution of
\(x=t/y\) shows that the quotient on the punctured \(C\)-branch
has principal part \(c/y\). The resulting class in \(H^1(C,\OO)\)
pairs by residues with a differential by evaluation at \(P\).
Pullback by the Abel map identifies \(H^1(\Jac(C),\OO)\)
with \(H^1(C,\OO)\). This proves the asserted cross term.

In the tangent space to the pointed-component and smoothing
deformation take an equivariant splitting for the elliptic
involution fixing the node. This is possible since \(p\ne2\).
The involution negates the smoothing direction and acts trivially
on the diagonal blocks. Thus a pure smoothing in this splitting
changes neither diagonal block.

For the marking on \(C\), the cover consists of \(C'\) joined to
two copies of \(E\) at the two lifts of \(P\). The Prym at the
node is \(E\times P(C,\ell)\), with \(E\) the anti-diagonal.
This is a polarized product since the restriction of the Jacobian
polarization to the minus part is twice the Prym polarization.
Apply the cross-term calculation at each edge separately, keeping
the other edge closed and using the product decomposition. The
two node parameters agree in coordinates related by the deck
transformation. The evaluations on an anti-invariant differential
have opposite signs. Passing to the anti-diagonal on the elliptic
side therefore adds the two contributions up to a unit. The
involution of \(E\) lifts by negating both copies, so again there
is no pure smoothing term on the diagonal. For a marking on \(E\)
the cover has a connected elliptic cover and two copies of \(C\).
The elliptic cover has no anti-invariant differential. The two
copies of \(C\) have no cross term to first order, since they
are separated by two edges. The minus part therefore has the
stated deformation. Equivalently the elliptic involution lifts,
preserving both points above the node, and acts trivially on
this minus part.
\end{proof}

The splittings just used can equally be taken in formal deformation
parameters. Stable curves have independent node parameters and
smooth deformations of their marked components
\cite[Proposition 1.5]{DM}. At an \(E\)-\(C\) node, the elliptic
involution is trivial on the locus keeping the node and negates the
normal line. Average the component coordinates and anti-average a
generator of the node ideal. \'Etale double covers lift uniquely
locally once the special cover is fixed. Over a compact-type
double cover the minus abelian scheme exists locally by taking the
image of \(1-\iota\) on the Jacobian, where \(\iota\) is the deck
involution. The polarization divided by two extends from the
smooth locus, or follows from the product description at the
special fibre and divisibility on two-torsion.

\begin{lemma}\label{lem:jet}
Consider a trait in \(S\) whose generic point gives an indecomposable
threefold and whose special value is a superspecial product
\(E\times\Jac(C)\) with \(C\) smooth of genus two. Suppose a
compact-type Torelli lift has been made, after base change if necessary.
On this trait let \(n\) be the order of the map to \(S\), measured
after the base change. Then the node parameter has order \(n\).
In the first nonconstant coefficient \eqref{eq:blocks}, the
attaching point on \(C\) has canonical image
\([2u\alpha+w\gamma]\). The unpointed component deformations start
in order at least \(n\), and the conclusions of Lemma~\ref{lem:node}
apply to the coefficients of order \(n\).
\end{lemma}
\begin{proof}
There are exactly two components in the special curve by the
product decomposition and stability. The cross block starts in
order \(n\) by \eqref{eq:blocks}. In the deformation of the
curve it is the node parameter times a vector nonzero at the
special point by Lemma~\ref{lem:node}. This gives the order and
the canonical image. For the diagonal parameters the Jacobians
of the unpointed components give local coordinates when the node
persists, by genus-two Torelli and the elliptic case. They do not
depend on the attaching point. In the splitting above the correction
to these blocks is divisible by the square of the node parameter,
by the elliptic involution. The same assertion holds on the Prym
diagonals. In the case of a marking on \(E\) it holds for the entire
Prym. Thus even motion of the attaching point in lower orders does
not affect the conclusions.
\end{proof}

\begin{lemma}\label{lem:hasse}
Suppose a deformation of an abelian surface over \(k[[z]]\) is
constant modulo \(z^n\), with tangent matrix \(X\) at order \(n\).
\begin{enumerate}
\item If the special surface is superspecial and \(X\ne0\),
the minimum order of the entries of \(V\) is \(n\).
\item Suppose the special surface is a product of a supersingular
elliptic curve and an ordinary elliptic curve, in that order. The
coefficient of \(z^n\) in \(\det V\) is a nonzero multiple of
\(X_{11}\). If \(\det V\) is identically zero and \(X_{12}\ne0\),
the first change of the line \(I\), in a Frobenius-pulled-back
frame constant to order \(n-1\) before pullback, is in order \(n\).
In particular \(\partial I\ne0\) if \(p\nmid n\).
\end{enumerate}
\end{lemma}
\begin{proof}
Work first over the dual numbers. By crystalline deformation
theory \cite[Theorems 2.4 and 2.7]{CO}, the special fibre
identifies the de Rham modules of all lifts with a fixed module,
functorially for lifted homomorphisms. Here one dualizes the
homology convention in that reference. Relative Frobenius is
a lift of the special Frobenius with constant target over the
dual numbers. Its pullback therefore has fixed matrix in this
identification, by comparison with the constant lift. Thus the
conjugate subspace and its Frobenius frame are fixed. The Hodge subspace moves by
the symmetric map \(X:\omega\to\omega^\vee\). Pair the moving
basis with the images under \(F\) of the dual Frobenius basis,
as in Lemma~\ref{lem:symp}. At a superspecial point these images
form a basis of \(\omega\), so the linear term in \(V\) is \(X\)
up to an invertible change of rows. At the indicated product
the first image is a nonzero multiple of the first Hodge vector,
and the second diagonal entry of \(V\) is a unit. The first row
therefore changes by a nonzero multiple of
\((X_{11},X_{12})\). Taking the determinant and the line spanned
by the second column gives the assertions. For order \(n\) apply
the first-order calculation to the deformation modulo \(z^{n+1}\),
which factors in formal parameters through the square-zero element
\(z^n\). The leading line coordinate is then a unit times \(z^n\).
\end{proof}

%% file: curve.tex
\section{A Hasse divisor with a moving image line}

Fix \(p\ge13\), and choose \(C,E,\ell_C\) and \(o\in S\) as in
Lemmas~\ref{lem:ordinary} and \ref{lem:choose}. Mark the universal
threefold on \(S\) by the two-torsion point specializing to
\((0,\ell_C)\) at \(o\). This is possible since \(\varphi\)
in \eqref{eq:flag} identifies its two-torsion with the constant
two-torsion of \(J\).

Let \(U\subset S\) be the open set of indecomposables. Over \(U\)
take the pullback of \(\M_3\to\A_3\), a finite flat cover of degree
two by Lemma~\ref{lem:tor}. Over \(S\) take the full proper pullback
of \(\M_3^{\ct}\to\A_3\). On it Lemma~\ref{lem:det} gives, for some
positive integer \(m\), an identification
\[
 (\det\EE)^m\simeq \Lambda^m,
\]
where \(\Lambda\) denotes the Hodge line from \(S\) and pullbacks
are implicit. In particular this identification is regular at the
singular curves as well. Let \(N\) be the norm of
\((\det V)^m\) over \(U\). It extends to a section of
\(\Lambda^{2m(p-1)}\) on \(S\). Indeed at any prime divisor each
generic lift extends over a discrete valuation ring by properness,
and the section has nonnegative order there. Normality gives
extension. Equivalently one can compute the norm on the generic
fibre and test all the codimension-one valuations of \(S\).

\begin{lemma}\label{lem:hassecurve}
The divisor of \(N\) is nontrivial. There is a unique integral
component \(D\) through \(o\), smooth there with tangent \(u=0\)
in \eqref{eq:blocks}, and
\[
 D^2\le (p-1)\lambda\cdot D .
\]
The generic point of \(D\) gives a smooth nonhyperelliptic
Jacobian.
\end{lemma}

\begin{proof}
Consider arcs through \(o\) of order one on \(S\). They are
generically in \(U\) since the product locus is isolated there.
After a finite base change take a compact-type lift using
Lemma~\ref{lem:tor}. The special Prym is \(E\times D_0\) with
\(D_0\) ordinary. By Lemmas~\ref{lem:jet} and \ref{lem:hasse}
the order of \(\det V\) on that lift is the ramification index
if \(u\ne0\), and strictly greater if \(u=0\). This applies to
both sheets. Indeed at any lift the determinant identification
is an isomorphism of lines on the whole trait, so changing its
trivialization costs only a unit. On a nonreduced length-two
generic fibre the norm of
a scalar section is its residual value squared. Consequently the
order of \(N\) on the original arc is \(2m\) for \(u\ne0\),
and greater for \(u=0\), allowing infinite order. Thus \(N\)
is nonzero with initial form a nonzero multiple of \(u^{2m}\).

Every component through \(o\) has generic point in \(U\). Its
tangent cone at \(o\) is supported on \(u=0\). Apply
Lemma~\ref{lem:jet} on a normalized branch, lifting after a finite
extension. The attaching point on \(C\) has canonical image
\([\gamma]\), so it is not Weierstrass. A generic hyperelliptic
involution would specialize to an automorphism acting by minus
one on the entire Jacobian, by separatedness and properness of
the isomorphism scheme of stable curves. On \(C\) this is the
hyperelliptic involution and it must fix the attaching point,
a contradiction.

The degree-two map is therefore \'etale at the generic point of
each such component. The two geometric lifts differ only by sign
on the polarized identification, so they give the same class
\(\ell\) and the same vanishing condition on the Prym. Both
contribute at least \(m\) to the norm divisor, counting residue
degrees. Hence the multiplicity \(2m\) at \(o\) leaves exactly
one smooth component with coefficient \(2m\). Intersecting the
effective divisor \(\operatorname{div}(N)-2mD\), which does not
contain \(D\), with \(D\) proves the inequality.
\end{proof}

Let \(\widetilde D\) be the normalization of \(D\). Take one
generic Torelli lift and normalize in its field of definition to
obtain \(\rho:B\to\widetilde D\) of degree \(d\le2\). This means
taking one of the field factors of the degree-two \'etale algebra
at the generic point. The morphism is separable and tame. The
family of smooth curves extends to a compact-type family over
\(B\) with the given polarized Jacobians, by representable
properness in Lemma~\ref{lem:tor}. Thus we are in the situation
of Section~\ref{sec:line}. Put
\[
 l=\lambda\cdot D,\qquad L=d l=\deg_B\EE .
\]
Here we used Lemma~\ref{lem:det}. We have \(l>0\) by
\eqref{eq:kbound}, since \(D\) passes through \(o\notin T\).
The second fundamental form in Lemma~\ref{lem:count} is essential
to the proof. Without it the degree of the second condition need
not give many distinct points.

\begin{proposition}\label{prop:moves}
On \(B\) the map \(V\) has generic rank one, \(s\) is generically
nonzero and \(\partial I\ne0\). The generic Prym is
indecomposable. Moreover
\begin{equation}\label{eq:gen}
 2g(B)-2\le (p+\tfrac{17}2)L .
\end{equation}
\end{proposition}
\begin{proof}
The determinant vanishes on \(B\), and at any point over \(o\)
the special Prym \(E\times D_0\) has \(p\)-rank one. This proves
the generic-rank and nonvanishing assertions for \(V,s\).
Since \(D\) is smooth at \(o\), the order \(n\) in
Lemma~\ref{lem:jet} is the ramification index, either one or two.
The cross term for the Prym is nonzero at order \(n\) by
Lemmas~\ref{lem:ordinary} and \ref{lem:node} and the choice of
\(\gamma\). The Prym is constant modulo that order. As \(p\nmid n\),
Lemma~\ref{lem:hasse} gives \(\partial I\ne0\). The same cross
term excludes a generic product splitting by specialization of
a projector, since the two special elliptic curves have different
\(p\)-ranks.

By adjunction and Lemma~\ref{lem:hassecurve},
\[
 2g(\widetilde D)-2\le D^2+K_S\cdot D
     \le (p-\tfrac12)l .
\]
The only possible branch points of \(\rho\) are over products or
hyperelliptic Jacobians by Lemma~\ref{lem:tor}. Lemma~\ref{lem:theta}
bounds their number on \(\widetilde D\) by \(18l\). A cover of
degree two adds at most \(18l=9L\) to Riemann--Hurwitz, and a
cover of degree one adds nothing. This proves \eqref{eq:gen}.
\end{proof}

%% file: boundary.tex
\section{Bounding the contribution at singular fibres}

We finish the proof by bounding both \(h\) and \(b\) in
Lemma~\ref{lem:count}. The bound on \(h\) concerns orders along the base curve. Use the families on \(B\) constructed
above and suppose that no smooth fibre \(X\) gives a supersingular
double cover.

\begin{lemma}\label{lem:prodbound}
The number of points of \(B\) above the product locus is at most
\(3L\). The sum of the orders of the map to \(\A_3\) at these
points is at most \(3L\).
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:theta} on \(B\), using the generic
nonhyperellipticity of Lemma~\ref{lem:hassecurve}.
\end{proof}

\begin{lemma}\label{lem:prodprym}
At points where the double cover has compact type and the Prym
is a product of elliptic curves, the sum of the orders in \(H\)
is at most \(5L\).
\end{lemma}
\begin{proof}
We can make finite base changes here, dividing the orders summed
over the resulting curve by its degree. First arrange an actual
double cover. For example take a multisection of \(X/B\) in the
smooth locus, normalize it and use the resulting section to
rigidify \(\mathcal L\) and its square. Such a multisection is
obtained from a general sufficiently ample divisor on the total
space avoiding the finitely many nodes. The generic Prym is an
indecomposable polarized surface by Proposition~\ref{prop:moves},
hence the Jacobian of a smooth genus-two curve. Take stable
reduction of this curve after a further finite base change.

The Hodge bundle for the resulting stable genus-two family has
degree \(L\) times the covering degree. To see the equality of
lattices, work over each local discrete valuation ring. The total space of each nodal family with smooth generic
fibre here is normal. At a node its completed local equation is
\(xy=t^e\) with \(e\ge1\), a hypersurface regular in codimension
one, and the special fibre is reduced. The relative \(\Pic^0\)
is represented by a separated scheme
\cite[\S9.4, Theorem 2]{BLR}. It is smooth by unobstructedness
of line bundles on curves, with semiabelian special fibre by
the normalization sequence. Hence it is the identity component
of the N\'eron model by \cite[\S7.4, Proposition 3]{BLR}.
Its invariant differentials are the
sections of the relative dualizing sheaf by duality. Apply this
to the two stable families and the compact-type quotient.
The isogeny \eqref{eq:isogeny} and a reverse isogeny composing
to multiplication by a power of two extend on N\'eron models.
They induce inverse isomorphisms up to a unit on invariant
differentials. The genus-two summand is precisely the minus part.
This argument includes the places of toric reduction.

At a point under consideration the Prym has good reduction, so
the genus-two stable fibre has compact type. It is a pair of
elliptic curves meeting at a node. Let \(r\) be the order of its
node parameter. By genus-two Torelli, the product divisor in
the local polarized deformation space has order \(r\) on this
trait. If \(V=0\) on the special fibre, the product is
superspecial. Lemma~\ref{lem:hasse} shows that the minimum order
of the entries of \(V\) equals the order of the entire polarized
deformation, at most \(r\). The comparison above respects
Verschiebung by functoriality on the generic fibre. Finally the
genus-two identity
\[
 10\lambda=\delta_{\rm irr}+2\delta_1
\]
in the Picard group of the stack of stable curves
\cite[(4.0.3)]{FV} bounds the sum of such \(r\)'s by five times
the Hodge degree. This proves the lemma.
\end{proof}

\begin{proposition}\label{prop:bound}
Under the assumption of no smooth solution on \(B\) one has
\[
 b\le 3L,\qquad h\le 8L.
\]
\end{proposition}
\begin{proof}
A zero of \(V\) on a smooth fibre gives \(p\)-rank zero for the
Prym. Off \(H\) the same is true of a zero of \(s\) by
\eqref{eq:second}. Both divisors are therefore supported above
products, proving the first bound by Lemma~\ref{lem:prodbound}.

If a cover of a singular compact-type curve has noncompact type,
the cohomology of its dual graph contributes a nonzero subspace
of \(H^1(\OO_Y)\) on which Frobenius is bijective, by the
normalization sequence. This subspace is anti-invariant since the
quotient graph is a tree and \(2\) is invertible. Thus \(V\)
cannot be zero. For clarity, if the marking is nonzero on \(j\)
components, the covering graph has two lifts of every edge and
one lift of each of these \(j\) vertices instead of two. It is
connected and has first Betti number \(j-1\).

It remains to consider the case of a marking on just one component.
The Prym is the product of the Prym on that component with the
Jacobians on the other components. This follows by taking the
minus part of the product polarization, as in
Lemma~\ref{lem:node}. All product Pryms have already been counted
in Lemma~\ref{lem:prodprym}. The only remaining possibility is
a curve \(E_1\cup C_1\) with the marking on \(E_1\), where
\(C_1\) is smooth of genus two and the Prym is \(\Jac(C_1)\).
At a point of \(H\) this surface is superspecial. Since the
elliptic factor is supersingular, the threefold is superspecial
as well. It cannot lie on the contracted section, whose value
is indecomposable.

If the order of the threefold deformation at this point is \(n\),
then the order of the map to \(S\) is also \(n\) by unramifiedness.
The last block in \eqref{eq:blocks} is nonzero in order \(n\).
By Lemmas~\ref{lem:node} and \ref{lem:jet} the Prym has exactly
this leading deformation. Lemma~\ref{lem:hasse} therefore gives
order \(n\) in \(H\). The sum of these orders is at most \(3L\)
by Lemma~\ref{lem:prodbound}. Adding the two estimates gives
\(h\le8L\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For \(p\ge13\) suppose there is no smooth solution on \(B\).
Lemma~\ref{lem:count} and Propositions~\ref{prop:moves}
and \ref{prop:bound} imply
\[
 \frac{p^2-1}{2}L-\frac{p-1}{2}h
   =\deg Z+h
   \le \left(p+\frac{21}{2}\right)L .
\]
Using \(h\le8L\) and \(L>0\) gives \(p^2-10p-14\le0\),
impossible for \(p\ge13\). Hence there is a smooth genus-three
fibre whose Prym is supersingular. Its connected \'etale double
cover has genus five by Riemann--Hurwitz and is supersingular by
\eqref{eq:isogeny}. For \(p=3,7,11\) apply
\cite[Theorem 1.2]{BP}, and for \(p=5\) apply
\cite[Proposition 4.1 and Example 4.3]{BP}.
\end{proof}

\paragraph{A check in characteristic five.}
For the example of Booher and Pries \cite[Example 4.3]{BP}, take
\(y^2=x^6+x^5+2\) and their Kummer plane \(y+z+w=0\).
The counts for the genus-two curve over the first two extensions
of \(\FF_5\) are \(6,16\), where the first field is \(\FF_5\)
itself. For the plane quartic the counts in degrees one through
three are \(6,46,126\). The corresponding numerators of the zeta
functions are
\[
 1-5T^2+25T^4,\qquad 1+10T^2+50T^4+125T^6 .
\]
Both have all slopes \(1/2\). The quartic's three partial
derivatives generate the full space of forms in degree seven,
certifying smoothness. The accompanying \texttt{anc/check.py}
recomputes these checks in finite fields using just integer
arithmetic.

\paragraph{Scope.}
The construction for \(p\ge13\) works with any supersingular
elliptic curve \(E\) in the starting product. It does not specify
an elliptic quotient of the smooth fibre, a field of definition
smaller than \(k\), or a formula for that fibre. It addresses the
unramified genus-five problem. The branched genus-six problem
\cite[Conjecture 5.10]{BP} is a separate question.

\paragraph{Verification and authorship.}
Run \texttt{python3 anc/check.py} with Python 3.10 or later and
assertions enabled. The computations check finite data only.
OpenAI Codex generated the arguments, text and program and assisted
with the literature search and checks. No part of this contribution
has been checked and understood by a human. The contributor is
\href{https://orcid.org/0009-0002-7614-381X}{Christopher D. Long
(ORCID 0009-0002-7614-381X)}.